\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools,booktabs,microtype}
\usepackage[a4paper,textwidth=151mm,textheight=228mm,centering,headsep=13pt]{geometry}
\usepackage{xcolor}
\definecolor{inkblue}{RGB}{20,63,105}
\usepackage[unicode,colorlinks,allcolors=inkblue,bookmarksnumbered]{hyperref}
\hypersetup{
  pdftitle={Martinet's question on 2-class towers of imaginary quadratic fields},
  pdfsubject={Finite 2-class towers in 2-class rank four},
  pdfkeywords={class field tower, imaginary quadratic field, 2-group, Redei matrix},
  pdfauthor={Brian Yu},pdfcreator={},pdfproducer={}
}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\F}{\mathbf F_2}
\newcommand{\Q}{\mathbf Q}
\newcommand{\Z}{\mathbf Z}
\newcommand{\K}[1]{\Q(\sqrt{#1})}
\newcommand{\symb}[2]{\left(\frac{#1}{#2}\right)}
\newcommand{\gen}[1]{\langle #1\rangle}
\DeclareMathOperator{\Cl}{Cl}
\DeclareMathOperator{\Gal}{Gal}
\newcommand{\Kone}{K_1}
\newcommand{\Ktwo}{K_2}
\newcommand{\Kthree}{K_3}
\newcommand{\linkdoi}[2]{\href{https://doi.org/#1}{\emph{#2}}}
\title[Martinet's question on $2$-class towers]{Martinet's question on $2$-class towers\\
of imaginary quadratic fields}
\author{Brian Yu}
\date{}

\begin{document}
\begin{abstract}
How large must the $2$-rank of the class group of an imaginary quadratic
field be to ensure that its Hilbert $2$-class field tower is infinite?
Martinet showed that five suffices. We show that four does not.
For example, $\mathbf Q(\sqrt{-766227})$ has $2$-class group
$(\mathbf Z/2\mathbf Z)^4$, and its tower stops at the third step.
The same holds for a family of relative density $3/2048$ among
imaginary quadratic fields of $2$-class rank four.
Complex conjugation $c$ accounts for finiteness.
In the Galois group of the tower over $\mathbf Q$, every element of the
fourth lower central subgroup is a single commutator $[c,u]$.
Thus $c$ inverts this subgroup, which must therefore be abelian.
We compute the first four lower central factors and prove that the
third step has degree at least $4$ and at most $64$. For the lower
bound we count relations over a field of degree $16$.
\end{abstract}
\maketitle

\section{Martinet's question}\label{sec:intro}

Let $K$ be an imaginary quadratic field. Form its Hilbert $2$-class
field, then the Hilbert $2$-class field of that field, and so on.
When can we be sure that this process goes on forever?

Write $K_0=K$. At each step $K_{n+1}$ is the largest unramified
abelian extension of $K_n$ of $2$-power degree. If two successive
fields agree, all the later fields agree with them. The first $n$
for which $K_n=K_{n+1}$ is the \emph{length} of the tower.

Denote the ideal class group of a number field $K$ by $\Cl(K)$,
its Sylow $2$-subgroup by $\Cl_2(K)$, and its $2$-rank by
$d_2(K)=\dim_{\F}(\Cl(K)/2\Cl(K))$. We could equally well count
the classes killed by $2$, as Martinet does \cite[p.~66]{Mar}.
Indeed, on any finite abelian group $A$ the kernel $A[2]$ and
cokernel $A/2A$ of doubling have the same order.

Martinet \cite[\S7, pp.~72--73]{Mar} asked for the least integer $t$
for which $d_2(K)\ge t$ implies that the tower is infinite for every
imaginary quadratic $K$. He obtained $4\le t\le5$. The upper bound
has a short proof. Suppose the tower stops and $d=d_2(K)>0$.
Its Galois group over $K$ needs $d$ generators. If it needs $r$
relations as a pro-$2$ group, the inequalities of Golod--Shafarevich
and Shafarevich give $d^2/4<r\le d+1$ \cite[\S7]{Mar}.
Thus $d\le4$. Can equality occur?

\begin{theorem}\label{thm:threshold}
The least integer in Martinet's question is $5$.
Indeed, the field $K=\K{-766227}$ satisfies
\[
   \Cl_2(K)\simeq(\Z/2\Z)^4
   \qquad\text{and}\qquad K_4=K_3 .
\]
\end{theorem}

Why $-766227$? The explanation lies in its five prime factors. For an odd
prime $p$ put $p^*=(-1)^{(p-1)/2}p$. The prime discriminant belonging
to $p$ is $p^*$, and those belonging to $2$ are $-4,8,-8$.
Take five prime discriminants $d_i$ at distinct primes $p_i$, with
$D=\prod_{i\in\Z/5\Z}d_i<0$. Put $K=\K D$ and
$E=\Q(\sqrt{d_0},\ldots,\sqrt{d_4})$.

\goodbreak
In which of the four fields $\K{d_j}$ with $j\ne i$ is $p_i$ inert?
Put a one in column $j$ of row $i$ if $p_i$ is inert there, and a
zero if it splits. This gives a matrix $F$ over $\F$, with
\[
 F_{ii}=0,\qquad (-1)^{F_{ij}}=\symb{d_j}{p_i}\quad(i\ne j),
\]
where we use the Kronecker symbol. Suppose that all five $d_i$ are
negative. Can we order them round a circle so that each prime is
inert in just the next two fields? If so, we say that $D$ satisfies
the \emph{circulant condition}, written in this order as
\begin{equation}\label{eq:B}
 d_i<0\quad(0\le i<5),\qquad
 F=\begin{pmatrix}
 0&1&1&0&0\\
 0&0&1&1&0\\
 0&0&0&1&1\\
 1&0&0&0&1\\
 1&1&0&0&0
 \end{pmatrix}.
\end{equation}

\begin{theorem}\label{thm:main}
If \eqref{eq:B} holds, then
$\Kone=E$, $\Cl_2(K)\simeq(\Z/2\Z)^4$, and $K_2\ne K_3=K_4$.
The field $E$ has $2$-class rank six. The last group
$\Gal(\Kthree/\Ktwo)$ is abelian, is not cyclic, and has exponent
dividing four. Its order satisfies
\[
                     4\le [\Kthree:\Ktwo]\le64 .
\]
\end{theorem}

This is the matrix B of V.~Y.~Wang
\cite[\S4.2, Remark~4.4 and Example~4.5]{Wan}.
Wang interchanges rows and columns off the diagonal of the
R\'edei matrix. Reversing our cyclic order has just this effect.
The symmetry that made it difficult to prove infinitude in case B
will help us prove finiteness. In the third lower central factor
it identifies five apparently different commutators.
We shall see that this leaves very little choice for the action
of complex conjugation on the next factor.

\begin{corollary}\label{cor:family}
The conclusions of Theorem~\ref{thm:main} hold for $\K{-7161q}$
whenever $q$ is a prime congruent to $107$ modulo $28644$.
\end{corollary}
\begin{proof}
Read the progression of \cite[Example~4.5]{Wan} in reverse order, taking
\[
 (d_0,d_1,d_2,d_3,d_4)=(-31,-7,-q,-11,-3).
\]
For $q=107$ the column pairs giving a minus sign are
$\{1,2\}$, $\{2,3\}$, $\{3,4\}$, $\{4,0\}$ and $\{0,1\}$ in row order.
One can do the calculation with ordinary Legendre symbols, since
$\symb{-r}{p}=\symb p r$ for distinct primes $p,r\equiv3\pmod4$.
By quadratic reciprocity the ten independent signs stay the same
as $q$ varies in its class modulo $4\cdot31\cdot7\cdot11\cdot3=28644$.
Since $107$ is prime to the modulus, Dirichlet's theorem supplies
infinitely many such primes. Setting $q=107$ gives
$-7161\cdot107=-766227$.
\end{proof}

There are smaller examples. The five factors $(-3,-19,-7,-11,-71)$
give $D=-311619$. The two examples of Wang \cite[Example~4.5]{Wan}
in which $-8$ occurs give $-73416$ and $-57288$.
All three satisfy \eqref{eq:B}. How often does this happen?

\begin{theorem}\label{thm:density}
Among imaginary quadratic fields of $2$-class rank four, in order of
increasing absolute discriminant, the proportion satisfying
\eqref{eq:B} tends to $3/2048$. In the same ordering the lower
relative density of fields with tower length three is therefore
at least $3/2048$.
\end{theorem}

One negative prime discriminant and four positive ones suffice
for infinitude \cite{Mou}. For other criteria in terms of R\'edei
matrices see \cite{Ben,Wan}. Boston and J.~Wang \cite[\S9]{BW}
found computational evidence for finiteness at $D=-5460$.
Their Conjecture~9.1 predicts that eighth powers generate an
abelian subgroup in certain descendants of candidate tower quotients.
Over $\Q$ we shall deduce such a conclusion from five local relations
and complex conjugation. Our test leaves $D=-5460$ open.

Sections~\ref{sec:local} and \ref{sec:cycle} settle Martinet's
question. To determine the length we bound the last group from
above in Section~\ref{sec:tail}, compute four factors in
Section~\ref{sec:exact}, and bound the last group from below in
Section~\ref{sec:length}. Sections~\ref{sec:density} and
\ref{sec:other} give the density and three further examples of
the commutator test.

\smallskip
\noindent\emph{What has been formalized.}
The \href{https://github.com/spiderduckpig/martinet-2-class-tower/tree/ad16ae1978743694091fa1ea2681f9109e15c299}{formal proof} in \href{https://github.com/spiderduckpig/martinet-2-class-tower/blob/ad16ae1978743694091fa1ea2681f9109e15c299/Audit.lean}{Lean 4.35.0-rc2} covers the
counterexample needed for Theorem~\ref{thm:threshold}.
For discriminant $-766227$,
\href{https://github.com/spiderduckpig/martinet-2-class-tower/blob/ad16ae1978743694091fa1ea2681f9109e15c299/Martinet.lean\#L40-L55}{\texttt{Martinet.counterexample}} exhibits an imaginary quadratic
field whose class group modulo squares has order $16$. It also
exhibits a finite unramified Galois $2$-extension, of derived length
at most three, containing every such finite extension in a fixed
algebraic closure. The declarations
\href{https://github.com/spiderduckpig/martinet-2-class-tower/blob/ad16ae1978743694091fa1ea2681f9109e15c299/Martinet.lean\#L24-L33}{\texttt{Martinet.field\_result}} and
\href{https://github.com/spiderduckpig/martinet-2-class-tower/blob/ad16ae1978743694091fa1ea2681f9109e15c299/Martinet/Rank.lean\#L60-L64}{\texttt{Martinet.card\_twoTorsion}} give respectively the rank
and the equality $|\Cl(K)[2]|=16$. This settles the question in view
of the classical upper bound. The arguments for exact length,
group structure and the results on families are given below.

\section{Inertia and the genus field}\label{sec:local}

In a fixed algebraic closure of $\Q$ let $M$ be the compositum
of all finite unramified Galois $2$-extensions of $K$.
We want to prove that $M$ is finite over $K$.
We shall do all our group theory in finite groups.

First observe that $E$ lies in $M$. At $p_i$ only the radical
$\sqrt{d_i}$ can ramify. Hence inertia in $E/\Q$ has order at most
two. It has order at least two, since it maps onto inertia in $K/\Q$.
The two orders agree even when $p_i=2$. No other finite prime ramifies,
and $K$ has no real place. Thus $E/K$ is unramified.
Moreover $[E:\Q]=32$. Indeed, in any product of the $d_i$ which is
a square, the valuation at each odd $p_i$ excludes the factor $d_i$.
The possible factor at $2$ is itself a nonsquare.

Now take any one of the extensions used to define $M$. Adjoin its
conjugate over $\Q$ and the field $E$. The compositum $L$ is Galois
over $\Q$ and still unramified over $K$. Its group over $K$ embeds
in a product of $2$-groups. Such fields $L$ therefore exhaust $M$,
which in particular is Galois over $\Q$. For each of them put
\[
   G=\Gal(L/\Q),\qquad H=\Gal(L/K).
\]
Both groups are finite $2$-groups. We write $G'$ for the commutator
subgroup of $G$, and similarly for other groups.

\begin{lemma}\label{lem:inertia}
Choose an inertia group above each $p_i$ in $L/\Q$. Each has order
two, and their five nonidentity elements $x_i$ generate $G$.
Restriction gives the identifications
\[
 V_1=G/G'\ \simeq\ \Gal(E/\Q)\ \simeq\ \F^5,
\]
in which $x_i$ changes the sign of $\sqrt{d_i}$ alone.
The image of $H$ is the hyperplane of vectors of even weight,
and that of complex conjugation $c$ is $\sum_{d_j<0}x_j$.
For each $i$ the centralizer of $x_i$ contains an element $f_i$
whose image is $\sum_j F_{ij}x_j$.
\end{lemma}
\begin{proof}
Since $L/K$ is unramified, the ramification indices in $L/\Q$
are the same as in $K/\Q$. This proves the assertion about inertia
and determines the five sign changes.

Suppose the $x_i$ fail to generate $G$. Some subgroup of index two
then contains them all. Being normal, it contains their conjugates
as well. Its fixed field would be a quadratic extension of $\Q$
unramified at every finite prime. Every quadratic field has a ramified finite prime, a contradiction.
Thus $G/G'$ is generated by five involutions, and it maps onto
$\Gal(E/\Q)$ of order $32$. The map must be an isomorphism.
To identify $H$ take the product of the five radicals. To identify
$c$ observe which of them are imaginary.

It remains to read a row of $F$ in $G$. Inertia, being normal of
order two in the decomposition group, is central there. In particular
$x_i$ commutes with any lift of arithmetic Frobenius. On the radical
$\sqrt{d_j}$, for $j\ne i$, the lift acts by the sign $\symb{d_j}{p_i}$.
Of the lift and its product with $x_i$, choose the one fixing
$\sqrt{d_i}$. This is the required $f_i$.
\end{proof}

A bound on the derived length, uniform in $L$, will suffice.
We need no estimate for $[L:K]$.

\begin{lemma}\label{lem:derived}
Suppose $G'''=1$ for every $L$ just considered. Then $M=\Kthree$.
If also $H'=G'$ for every such $L$, then $\Kone=E$ and
$\Cl_2(K)\simeq(\Z/2\Z)^4$.
\end{lemma}
\begin{proof}
Take the fixed fields of $H,H',H'',H'''$ in turn. They start at
$K$ and end at $L$, since $H'''\le G'''$. Each step is an
unramified abelian extension of $2$-power degree. If the field at
step $j$ lies in $K_j$, the compositum of the next field with $K_j$
is again unramified and abelian of $2$-power degree over $K_j$.
It therefore lies in $K_{j+1}$. By induction $L\subseteq K_3$.

Conversely, uniqueness of the Hilbert $2$-class field at each step
makes every $K_j$ Galois over $K$. Each $K_j$ is finite by class
field theory, unramified over $K$ and of $2$-power degree.
Thus $K_3\subseteq M$, proving equality.

We can now take $L=M$. If $H'=G'$, its fixed field is both $K_1$,
by maximality, and $E$, by Lemma~\ref{lem:inertia}. Artin reciprocity
gives $\Cl_2(K)\simeq\Gal(E/K)\simeq(\Z/2\Z)^4$.
\end{proof}

\section{A commutator with complex conjugation}\label{sec:cycle}

Why should an involution make a subgroup abelian? If $c^2=1$, then
$c$ inverts every commutator $[c,u]$. It need not invert a product
of two such commutators. For the groups arising from \eqref{eq:B} we shall prove that
every element of the fourth lower central subgroup is
\emph{one} commutator with $c$.

Let $G$ be generated by involutions. Put $\gamma_1=G$,
$\gamma_{n+1}=[G,\gamma_n]$ and $V_n=\gamma_n/\gamma_{n+1}$.
Our convention is $[g,h]=ghg^{-1}h^{-1}$. We use the same brackets
for the induced Lie product, and the same letter for an element and
its image in a factor. Since $V_1$ is elementary abelian and
$V_{n+1}=[V_1,V_n]$, bilinearity gives the same assertion for every
$V_n$. Thus the lower central series agrees here with the lower
$2$-central series. Over $\F$ the alternating bracket is symmetric.
It satisfies Jacobi's identity.

Write $S\colon V_n\to V_{n+1}$ for the map induced by squaring.
The rules we need from the mixed Lie algebra \cite[\S2]{LM} are
\begin{align}
 S(v+w)&=Sv+Sw, &
 [x,Sv]&=S[x,v] && (v,w\in V_n,\ n\ge2,\ x\in V_1),\label{eq:S}\\
 [x,[x,v]]&=S[x,v] &&&& (x\text{ represented by an involution}).
 \label{eq:twice}
\end{align}
For completeness, $[\gamma_i,\gamma_j]\subseteq\gamma_{i+j}$
shows that the square is well defined on the factors. It also gives
additivity when $2n\ge n+2$. In degree one the rule is instead
$S(v+w)=Sv+Sw+[v,w]$. In expanding $[g,h^2]$ for $h\in\gamma_n$
we may ignore $[\gamma_n,\gamma_{n+1}]$ modulo $\gamma_{n+3}$
when $n\ge2$. This gives the second formula in \eqref{eq:S}.
Finally, if $x^2=1$, then $[x,[x,h]]=[x,h]^{-2}$.
Passing to the appropriate factor gives \eqref{eq:twice}.

\begin{lemma}\label{lem:lift}
Suppose $G$ is a finite $2$-group generated by involutions, $c\in G$,
$c^2=1$, and for some $n\ge2$ we have
\begin{equation}\label{eq:test}
       V_{n+1}=S V_n=[c,V_n].
\end{equation}
Then $\gamma_{n+1}$ is abelian. In fact, each of its elements is
$[c,u]$ for some $u\in\gamma_n$.
\end{lemma}
\begin{proof}
It is enough to test one pair of successive factors. For by
\eqref{eq:S} we have
\[
 V_{n+2}=[V_1,S V_n]=S[V_1,V_n]=S V_{n+1}
        =S[c,V_n]=[c,V_{n+1}].
\]
Induction gives \eqref{eq:test} in every higher degree.

Take $g\in\gamma_{n+1}$. For $u=1$ the equation $[c,u]=g$ holds
modulo $\gamma_{n+1}$. Suppose we have solved it modulo
$\gamma_{m+1}$, where $m\ge n$. Choose $v\in\gamma_m$ so that
$[c,v]\equiv[c,u]^{-1}g\bmod\gamma_{m+2}$. Then
\[
 [c,uv]=[c,u]\,u[c,v]u^{-1}
       \equiv[c,u][c,v]\equiv g\pmod{\gamma_{m+2}}.
\]
Since $G$ is nilpotent, finitely many corrections give equality.
Conjugation by $c$ now acts on $\gamma_{n+1}$ by inversion.
Inversion is a homomorphism only in an abelian group.
\end{proof}

\begin{proposition}\label{prop:cycle}
Let five involutions $x_i$, indexed modulo five, generate a finite
$2$-group $G$. Let $c^2=1$ and suppose that the image of $c$ in
$V_1$ is $\sum_i x_i$. Assume the five relations
\begin{equation}\label{eq:bin}
    [x_i,x_{i+1}]=[x_i,x_{i+2}]=:b_i\qquad\text{in }V_2 .
\end{equation}
Then $V_4=S V_3=[c,V_3]$. In particular
$\gamma_4$ is abelian and $G'''=1$.
\end{proposition}

\begin{proof}
Each of the ten pairs occurs once in \eqref{eq:bin}, so the five
$b_i$ span $V_2$. Fix $i$. Of the five brackets $[x_r,b_i]$ we know
three at once. For $r=i,i+1,i+2$ they equal $S b_i$ by
\eqref{eq:twice}. To find a fourth, apply Jacobi's identity to
$x_i,x_{i+1},x_{i+2}$. We obtain
\[
  0=[x_i,b_{i+1}]+[x_{i+1},b_i]+[x_{i+2},b_i]=[x_i,b_{i+1}].
\]
Replacing the last entry of the triple by $x_{i+3}$ gives
\[
  [x_{i+3},b_i]=[x_{i+1},b_{i+3}].
\]
The bracket on the right is the one on the left with $i$ advanced
by three places. These advances run through all five indices.
Call the common value $a$. This gives the whole table
\begin{equation}\label{eq:table}
\begin{array}{c|ccccc}
 r-i&0&1&2&3&4\\ \hline
 [x_r,b_i]&S b_i&S b_i&S b_i&a&0
\end{array}
\;.
\end{equation}
Thus six elements suffice to span $V_3$, namely $a$ and the five $S b_i$.

We can now write $a=[x_r,b_{r-3}]$ with any $x_r$ on the outside. Hence $[x_r,a]=S a$ for every $r$.
By \eqref{eq:S} the brackets with the other five generators also
belong to $S V_3$. This proves $V_4=S V_3$. Summing over $r$ in
\eqref{eq:table} and using $5\equiv1\pmod2$, we obtain
\[
   [c,b_i]=S b_i+a,\qquad [c,a]=S a,\qquad
   [c,S b_i]=S^2 b_i+S a.
\]
The last two formulas give $S a$ and every $S^2b_i$ in $[c,V_3]$.
Lemma~\ref{lem:lift} makes $\gamma_4$ abelian, and
$G''=[\gamma_2,\gamma_2]\le\gamma_4$ gives $G'''=1$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:threshold} and the bound $K_4=K_3$]
By \eqref{eq:B} and Lemma~\ref{lem:inertia}, $f_i$ has image
$x_{i+1}+x_{i+2}$ in $V_1$. Thus $[x_i,f_i]=1$ gives precisely
\eqref{eq:bin} in $V_2$. All the radicals are imaginary, so complex
conjugation has the required image. Proposition~\ref{prop:cycle}
gives $G'''=1$.

It remains to identify $H'$. In $V_2$ we have
\[
 [x_i+x_{i+1},x_i+x_{i+2}]=b_i+b_i+b_{i+1}=b_{i+1}.
\]
The two vectors on the left have even weight. It follows that
$H'\gamma_3=G'$. In $G/H'$ the second and third lower central
subgroups are therefore equal. By nilpotence both are trivial,
so $H'=G'$. Lemma~\ref{lem:derived} gives $K_1=E$, the asserted
class group and $M=K_3$. Taking $q=107$ in Corollary~\ref{cor:family}
now excludes $t=4$.
\end{proof}

\section{An upper bound on the last step}\label{sec:tail}

For the moment let $G$ be any group satisfying the hypotheses of
Proposition~\ref{prop:cycle}. We shall use the notation
\[
 B=\gamma_2,\qquad A=\gamma_4,\qquad
 y_i=[x_i,x_{i+1}]=(x_i x_{i+1})^2.
\]
Let $u$ be a lift to $\gamma_3$ of the element $a$ in \eqref{eq:table}.
By $U^m$ we mean the subgroup generated by the $m$th powers of the
elements of $U$.

\begin{proposition}\label{prop:central}
The subgroups $A$ and $B$ satisfy
\[
    A=G^8=B^4=\gen{y_i^4: i\in\Z/5\Z}\ \le Z(B),
    \qquad B'\le A^2 .
\]
Moreover $\gamma_3$ is abelian and $[G:\gamma_3]\le2^{10}$.
\end{proposition}
\begin{proof}
One generator of $V_4$ drops out. Indeed, computing $[c,[c,b_i]]$
by \eqref{eq:twice} and then by linearity gives
\[
 S^2b_i+S a=S[c,b_i]=[c,S b_i+a]=S^2b_i.
\]
Cancelling $S^2b_i$ gives $S a=0$. The images of the $y_i^4$,
namely the $S^2b_i$, therefore span $V_4$. Squaring maps each subsequent factor onto the next,
so $y_i^{\,4\cdot2^j}$, for $0\le i<5$, span $V_{4+j}$ modulo
$\gamma_{5+j}$. Starting at the bottom of the series and working
backwards, we see that the $y_i^4$ generate $A$ and that
$\gamma_5=A^2$. Since each $y_i$ is itself a square, the inclusions
$G^8\le\gamma_4$ and $B^4\le A$ give the asserted equalities.

Next consider $[x_r,[x_s,b_j]]$ in $V_4$. By \eqref{eq:table} and
$S a=0$ it equals $S^2b_j$ if both $r$ and $s$ lie in
$\{j,j+1,j+2\}$, and vanishes otherwise. Interchanging $r$ and $s$
does nothing. By Jacobi's identity $[[x_r,x_s],b_j]=0$, whence
$B'\le\gamma_5=A^2$.

Why does $B$ centralize $A$? Let $J$ be the image of $G$ in
$\operatorname{Aut}(A)$ under conjugation. The image of $c$ is
central, since it acts by inversion. In $V_2(J)$ this gives
$0=[x_i,c]=b_{i-1}+b_{i-2}$. All the $b_i$ are therefore equal.
The zero in the last column of \eqref{eq:table} now implies
$V_3(J)=0$. By nilpotence $\gamma_3(J)=1$. Consequently all the
$y_i$ induce the same automorphism of $A$. Each $y_i$ fixes its
own fourth power, so this automorphism fixes every generator of $A$.
It follows that $J'=1$, as required.

Finally \eqref{eq:table} gives $\gamma_3=\gen{B^2,u,A}$.
Since $B'\le A\le Z(B)$, commutators in $B$ are multiplicative in
each variable. For $b,b'\in B$ we have $[b,b']^4=[b^4,b']=1$,
and hence $[b^2,(b')^2]=1$. Since $u^2$ belongs to $A$, we also have
$[u,b^2]=[u^2,b]=1$. The stated generators of $\gamma_3$ commute.
Each of the first two factors has order at most $2^5$, as required.
\end{proof}

We have bounded the orders of the elements of $B'$. To bound the
order of $B'$ itself we look at the action of $G$ on $A[2]$.

\begin{proposition}\label{prop:last}
The exponent of $B'$ divides four, and $|B'|\le64$.
\end{proposition}
\begin{proof}
Write $A$ additively and denote conjugation by $x_r$ on $A$ by
$\alpha_r$. Since $B=\gen{y_i,u,A}$ and $A\le Z(B)$, the elements
\[
     d_{ij}=[y_i,y_j],\qquad e_i=[y_i,u]
\]
generate $B'$. We have just seen that $4d_{ij}=2e_i=0$.

Fix $r$. Let $\sigma_i$ be the indicator of $r-i\in\{0,1,2\}$ and
$\delta_i$ that of $r-i=3$. Modulo $A$, conjugation by $x_r$ fixes
$u$ and takes $y_i$ to $y_i^{(-1)^{\sigma_i}}u^{\delta_i}$,
by \eqref{eq:table}. On taking commutators we find that $G$ fixes
every $e_i$ and that
\begin{equation}\label{eq:act}
 \alpha_r d_{ij}
 =(-1)^{\sigma_i+\sigma_j}d_{ij}+\delta_i e_j+\delta_j e_i .
\end{equation}
We may ignore signs on the $e_i$, since $2e_i=0$.
Conjugation by $c$ takes $y_i$ to $y_i^{-1}u$ modulo $A$.
On $A$ itself it acts by inversion. Comparing the two ways of
computing its effect on $d_{ij}$ gives
\begin{equation}\label{eq:double}
       -d_{ij}=d_{ij}+e_i+e_j,\qquad 2d_{ij}=e_i+e_j.
\end{equation}

Put $r_0=\dim_{\F}2B'$. We shall show that $r_0\le1$.
On $A[2]=\{v\in A:2v=0\}$ consider the linear map
\[
       \Phi(v)=\big((\alpha_{l-1}-1)v\big)_{l\in\Z/5\Z}.
\]
By \eqref{eq:double} we already have $2B'\subseteq\ker\Phi$.
For a lower bound on the image, take three distinct indices $i,j,k$.
The sum $z_{ijk}=d_{ij}+d_{jk}+d_{ki}$ belongs to $A[2]$, since its
double vanishes. The vector $\Phi(z_{ijk})$ vanishes
outside $i,j,k$, where its entries are
\[
   i:\ e_j+e_k,\qquad j:\ e_k+e_i,\qquad k:\ e_i+e_j.
\]
Indeed, by \eqref{eq:act} and \eqref{eq:double} the coefficient of
$e_i$ in $(\alpha_r-1)z_{ijk}$ is
$\sigma_j+\delta_j+\sigma_k+\delta_k$ modulo two. Now
$\sigma_j+\delta_j$ vanishes just when $j=r+1$, which explains
the shift of index in $\Phi$.

Let $U$ be the even hyperplane in $\F^5$ with coordinate vectors
$\varepsilon_i$ in the ambient space. Restricting the map
$\varepsilon_i\mapsto e_i$ to $U$ gives a surjection $f\colon U\to2B'$
by \eqref{eq:double}. Identify $A[2]^5$ with $\F^5\otimes A[2]$.
Then the $\Phi(z_{ijk})$ span the image of the map
\[
 \bigwedge\nolimits^2 U\longrightarrow U\otimes 2B',
 \qquad v\wedge w\longmapsto v\otimes f(w)+w\otimes f(v).
\]
To see this, fix $k$ and use the basis $\varepsilon_i+\varepsilon_k$
of $U$ for $i\ne k$. Each pair of basis vectors gives the corresponding
three coordinates above. Extend a basis of $\ker f$ to a basis of $U$.
Among the resulting basis products only those between two vectors
of $\ker f$ go to zero. Indeed the images of the remaining basis products have
disjoint nonempty supports in the tensor basis. The kernel is
therefore $\bigwedge^2\ker f$.

The kernel contributes at least $r_0$ dimensions, and the image
at least $6-\binom{4-r_0}{2}$. Since $A$ is abelian on at most five
generators, we have
\[
     r_0+6-\binom{4-r_0}{2}\le\dim_{\F} A[2]\le5.
\]
Already $r_0=2$ would give seven on the left, and larger values
give still more. Hence $|B'|=|B'[2]|\cdot|2B'|\le2^5\cdot2$.
\end{proof}

Return now to $L=M$. We know that $H'=B$. It follows that
$\Gal(K_3/K_2)=H''=B'$, so Proposition~\ref{prop:last} gives the
upper bounds in Theorem~\ref{thm:main}.

\section{Exact lower central factors}\label{sec:exact}

Up to this point, any extra relations in $G$ could only have helped
us. To prove that the third step really occurs we must show that
certain elements survive. Here we use the fact that $H=\Gal(M/K)$
is the group of the full tower.

\begin{theorem}\label{thm:layers}
If \eqref{eq:B} holds, the first four lower central factors of $G$
have dimensions $5,5,6,5$, in that order. For $C=\Cl_2(E)$ we have
\[
     \dim_{\F} C/2C=6,\qquad
     \dim_{\F} 2C/4C=\dim_{\F}4C/8C=5 .
\]
In particular the degree of $M$ over $K$ is at least $2^{20}$.
\end{theorem}

\begin{proof}
We know from Section~\ref{sec:cycle} that $H'=G'$ and that $H$
needs four generators. By Shafarevich's relation bound for the
imaginary quadratic field $K$ \cite[\S7]{Mar},
$\dim_{\F}H^2(H,\F)\le5$. This is where the arithmetic enters
the count.

Let $T$ be the free product of five groups of order two, with
generators $X_i$. Send $X_i$ to $x_i$ and call the kernel $R$.
Even words form a subgroup $Y$ free on the four letters $X_0X_i$
with $i\ne0$. Indeed, adjoining the involution $X_0$ to the free
group on these letters, with $X_0$ inverting each of them, gives
back the presentation of $T$. We have $H=Y/R$.
Put $R_1=R$ and $R_{j+1}=R_j^2[T,R_j]$.
In the five-term sequence for $1\to R\to Y\to H\to1$,
inflation $H^1(H,\F)\to H^1(Y,\F)$ is an isomorphism and
$H^2(Y,\F)=0$. Hence
\begin{equation}\label{eq:rel}
 \dim_{\F} R/R_2\le
 \dim_{\F} R/(R^2[Y,R])=\dim_{\F} H^2(H,\F)\le5 .
\end{equation}

For comparison we compute the second and third factors of $T$ itself.
There are ten pairs of letters. Their brackets span $V_2(T)$.
In degree three we have their ten squares and, for each triple
of distinct letters, two brackets by \eqref{eq:twice} and Jacobi's
identity. To check independence, keep two letters and kill the rest,
mapping the two to generating reflections of the dihedral group
of order $16$. This detects their commutator in degree two and its
square in degree three. For three letters use instead
$I+E_{12},I+E_{23},I+E_{34}$ in $\mathrm{UT}_4(\F)$, in any prescribed
order. The bracket with the middle letter on the outside is trivial.
The other two give $I+E_{14}$. Permuting the letters thus separates
the two independent brackets for that triple. We obtain
$\dim V_2(T)=10$ and $\dim V_3(T)=10+2\binom53=30$.

Lift $f_i$ from Lemma~\ref{lem:inertia} to $F_i^*\in T$ and put
$\rho_i=[X_i,F_i^*]$. We have $R\le\gamma_2(T)$, since $T$ and $G$
have the same abelianization. In $V_2(T)$ the image of $\rho_i\in R$
is the sum of the two pairs starting at $i$ in \eqref{eq:bin}.
The five sums have disjoint supports. Thus all five dimensions
allowed by \eqref{eq:rel} are accounted for, and
$R\cap\gamma_3(T)=R_2$. This leaves $\dim V_2(G)=5$.

How many dimensions are lost in passing from $V_3(T)$ to $V_3(G)$?
Modulo $R_3$ the subgroup $R_2$ is central of exponent two.
The three subgroups lemma gives $[T',R]\le R_3$, so commutation
induces a bilinear map $T/T'\times R/R_2\to R_2/R_3$.
Also squaring on $R/R_2$ is additive with values in $R_2/R_3$,
since $[R,R]\le[T',R]$. Each $X_i$ inverts $\rho_i$.
We are left with $25$ generators for $R_2/R_3$, the five $\rho_i^2$
and the twenty $[X_j,\rho_i]$ with $j\ne i$.

One of these generators is redundant. Lift $c$ to $Z\in T$.
Then $Z^2\in R$. By the square law in degree one its image in
$V_2(T)$ is the sum of all ten pairs. Hence
\[
          Z^2\equiv\prod_i\rho_i \pmod{R_2}.
\]
Expand $[Z,Z^2]=1$ modulo $R_3$. Every $[X_j,\rho_i]$ occurs once,
including the five diagonal terms, which represent the $\rho_i^2$.
This is a relation among all $25$ generators. Thus
$\dim R_2/R_3\le24$ and $\dim V_3(G)\ge30-24=6$.
The table \eqref{eq:table} gives the reverse inequality. Equality
forces $R\cap\gamma_4(T)=R_3$.

For degree four fix $i$ and use two reflections $s,t$ whose product
has order $16$ in the dihedral group of order $32$. Map $X_i$ to
$s$, both $X_{i+1}$ and $X_{i+2}$ to $t$, and the other letters to
$1$. The five sums of pairs vanish in degree two. Thus $R$ maps
into the third lower central subgroup and $R_3$ into the fifth,
which is trivial. The map on $\gamma_4(T)$ consequently factors
through $V_4(G)$. Among the five elements $(X_jX_{j+1})^8$ it detects
exactly the one with $j=i$. These five classes are independent.
They span by Proposition~\ref{prop:central}.

Finally, $K_1=E$ and $K_2=M^{B'}$, so class field theory identifies
$C$ with $B/B'$. Recall that $B'\le A^2$ and $A=B^4$.
The image of $S\colon V_2\to V_3$ is $B^2/A$. It has dimension five,
since adjoining $a$ to it spans the six-dimensional space $V_3$.
We obtain $\dim C/2C=5+6-5=6$. The next two dimensions are
$\dim B^2/A=5$ and $\dim A/A^2=5$. The degree estimate follows
from $[G:\gamma_5]=2^{5+5+6+5}$ and $[G:H]=2$.
\end{proof}

\section{The tower has length three}\label{sec:length}

Can $B'$ be trivial? To exclude this possibility
we shall find a subgroup $P$ of $H$ for which the
quotient $P/B'$ needs at least two more relations than $P$ itself.

Write $H^j(J)=H^j(J,\F)$, with trivial action on the coefficients.
For a finite $2$-group $J$ put $d(J)=\dim H^1(J)$ and
$r(J)=\dim H^2(J)$.

\begin{lemma}\label{lem:restriction}
Let $B$ have index two in a finite $2$-group $P$. Take $s\in P\setminus B$
and let $g$ act on $B$ by conjugation by $s$. Suppose that a character
$\varepsilon\colon B\to\F$ fixed by $g$ takes the value one on $s^2$.
Then
\[
                   r(P)=\dim H^2(B)^g .
\]
No commutativity assumption on $B$ is needed.
\end{lemma}
\begin{proof}
Let $\eta\colon P\to\F$ have kernel $B$. We can lift $\eta$ to
$\Z/4\Z$ by sending $s$ to $1$ and $b\in B$ to $2\varepsilon(b)$.
Invariance under $g$ gives compatibility with conjugation, and
$\varepsilon(s^2)=1$ gives compatibility with squaring $s$.
It follows that $\eta\smile\eta=0$. Indeed, if we lift the values
of a character $\lambda$ to the integers $0,1$, the carry in
adding two of them is $\lambda(b)\lambda(b')$. Thus the obstruction
to lifting modulo four is precisely the cup square.

Consider the short exact sequence of $P$-modules
\[
 0\longrightarrow\F\xrightarrow{\ \mathrm{diag}\ }\F[P/B]
       \xrightarrow{\ \mathrm{sum}\ }\F\longrightarrow0.
\]
Under Shapiro's isomorphism the first two maps induce restriction
and corestriction \cite[\S3]{Bro}. If $e$ is the basis vector at
the identity coset, then $pe-e=\mathrm{diag}(\eta(p))$.
Lifting a cochain by multiplying it by $e$ therefore gives
$\eta\smile-$ as connecting map. In particular we have the exact sequence
\[
 H^1(P)\xrightarrow{\ \eta\smile-\ }H^2(P)
 \xrightarrow{\ \mathrm{res}\ }H^2(B)
 \xrightarrow{\ \mathrm{cor}\ }H^2(P)
 \xrightarrow{\ \eta\smile-\ }H^3(P).
\]
Since two successive multiplications by $\eta$ give zero,
$\ker\mathrm{res}\subseteq\operatorname{im}\mathrm{cor}$.
The double coset formula says that $\mathrm{res}\,\mathrm{cor}=1+g$.
Its kernel is the fixed space we want. Counting first the kernel
of $\mathrm{cor}$ and then the part of its image killed by restriction
gives
\[
 \dim H^2(B)^g
 =\dim\ker\mathrm{cor}+\dim\ker\mathrm{res}
 =\dim\operatorname{im}\mathrm{res}+\dim\ker\mathrm{res}
 =r(P). \qedhere
\]
\end{proof}

\begin{proof}[Proof of the lower bound in Theorem~\ref{thm:main}]
By Theorem~\ref{thm:layers} the abelian group $C=B/B'$, written
additively, has the form
\[
         C\simeq\Z/2\Z\oplus\bigoplus_{i=0}^4\Z/2^{m_i}\Z,
         \qquad m_i\ge3 .
\]
The images of $y_0,\ldots,y_4,u$ span $C/2C$ and hence form a basis.
Since $S a=0$, the image of $u^2$ belongs to $8C$. Subtracting
a suitable element of $4C$ from the image of $u$ makes its double
zero. We may do this by changing $u$ by an element of $A$.
Thus $C[2]$ maps onto the line $\gen{\bar u}$ in $C/2C$, for
only the summand of order two in the display can contribute to
this image.

Consider the action of $Q=H/B\simeq\F^4$ on $C$ by conjugation.
We claim that some $g\ne1$ in $Q$ satisfies
\[
                    \dim_{\F} C[2]^g\ge4 .
\]
Each of the fifteen involutions fixes a subspace of dimension at
least three in $C[2]$, since $(g-1)^2=0$ there. Could all fifteen
dimensions equal three? The orbit count on $C[2]$ would then be
$(64+15\cdot8)/16$, which is not an integer.

Choose such a $g$, lift it to $s\in H$, and put $P=\gen{s,B}$ and
$\bar P=P/B'$. In the even hyperplane write $g=\sum g_i x_i$.
By \eqref{eq:table} the action on $C/2C$ fixes $\bar u$ and sends
$\bar y_i$ to $\bar y_i+g_{i+3}\bar u$. Thus the image of $g-1$
on this space is precisely the line $\gen{\bar u}$.

The class of $s^2$ lies off this line. Indeed its image in $V_2$
is nonzero, whereas $u$ belongs to $\gamma_3$. To check this,
observe that $g$ has weight two or four. In weight two its square
in the graded group is the $b_i$ corresponding to the pair in
\eqref{eq:bin}. In weight four write $g=c+x_i$. Then
$Sg=[c,x_i]=b_{i-1}+b_{i-2}$. In either case use the independence
of the $b_i$ proved in Theorem~\ref{thm:layers}.
Modulo $2C$ the Frattini subgroup of $\bar P$ is therefore spanned
by two independent vectors, $\bar u$ and the class of $s^2$.
Indeed the commutators contribute $(g-1)C$ and the squares contribute
only the class of $s^2$ in addition. We conclude that
\[
           d(P)=d(\bar P)=1+6-2=5,
\]
since $B'\le P'$.

We now count relations in $\bar P$. Put $V=\operatorname{Hom}(C,\F)$.
Its fixed space $W=V^g$ is the annihilator of $\bar u$ and has
dimension five. Some member of $W$ takes the value one on $s^2$,
so Lemma~\ref{lem:restriction} identifies $r(\bar P)$ with
$\dim H^2(C)^g$.

First count the classes of abelian extensions. They form a subspace
of $H^2(C)$ naturally isomorphic to $\operatorname{Hom}(C[2],\F)$.
The character belonging to an extension sends an element of $C[2]$
to the square of any lift. On each cyclic summand this records
whether a lift of its generator has the original order or twice
that order. If all the orders are unchanged the extension splits.
Doubling the order of any one cyclic factor realizes the corresponding
basis character. This proves the isomorphism. An operator and its
dual have the same rank, so the fixed space here has dimension
$\dim C[2]^g\ge4$.

There are eleven more fixed classes. Choose a basis $w_1,\ldots,w_5$
of $W$, take $\tau\in V\setminus W$, and set
$v=(1+g)\tau\in W\setminus\{0\}$. Every $w\in W$ kills $C[2]$
and hence lifts to a character with values in $\Z/4\Z$.
In particular $v\smile v=0$. Since $g\tau=\tau+v$, the classes
\[
       w_i\smile w_j\quad(i<j),\qquad v\smile\tau
\]
are fixed. To see that they are independent modulo the abelian
extensions, take commutator pairings. The cocycle
$\lambda(b)\mu(b')$ gives $\lambda\wedge\mu$.
The first ten products give a basis of $\bigwedge^2 W$, and
$v\wedge\tau$ lies outside that space. Thus $r(\bar P)\ge4+11=15$.

For $P$ itself we return to arithmetic. The field $M^P$ contains
$K$ and has degree $32/2=16$ over $\Q$. The extension $M/M^P$
is unramified. Moreover $M$ has odd class number, since
$M=K_3=K_4$. Applying the relation bound
\cite[\S7(ii), p.~72]{Mar}, also given in \cite[pp.~1416--1417]{HMR},
we obtain
\[
   r(P)-d(P)\le
   \dim_{\F}\mathcal O_{M^P}^{\times}/(\mathcal O_{M^P}^{\times})^2=8
\]
by the unit theorem for the totally imaginary field $M^P$.
Hence $r(P)\le5+8=13$.

The difference must come from $B'$. Indeed the five-term sequence
for $1\to B'\to P\to\bar P\to1$ is exact at the middle term of
\[
       H^1(B',\F)^P\longrightarrow H^2(\bar P,\F)
           \xrightarrow{\ \mathrm{inf}\ } H^2(P,\F).
\]
Thus $d(B')\ge r(\bar P)-r(P)\ge2$. In particular $B'$ is
noncyclic and $[K_3:K_2]=|B'|\ge4$.
\end{proof}

\section{Frequency of the circulant condition}\label{sec:density}

\begin{proof}[Proof of Theorem~\ref{thm:density}]
By genus theory \cite[p.~66]{Mar} we must count discriminants
with five prime factors. Put
\[
      L=\log\log X,\qquad N(X)=\frac{X L^4}{4!\log X}.
\]
The even discriminants have only four odd prime factors and contribute
$O(XL^3/\log X)$. For the odd ones we must count tuples
$2<p_1<\cdots<p_5$ with product at most $X$ and congruent to $3$
modulo four. We shall obtain $N(X)/2$ as the main term. Requiring
all five primes to be $3\bmod4$ changes this to $N(X)/32$.
Among the latter tuples the ten signs $\symb{p_j}{p_i}$ for $i<j$
occur in all combinations with equal frequency in the limit.
For related counts see Rhoades \cite[Theorems 3.1 and 4.1]{Rho}.
We give the argument with the product of the primes bounded by $X$,
since this is the ordering by absolute discriminant.

Discard products below $\sqrt X$. This costs at most $\sqrt X$
tuples and leaves $p_5\ge X^{1/10}$. If $m=p_1\cdots p_4$, there
are now $O(X/(m\log X))$ choices for $p_5$. Summing the analogous
estimate for four primes gives the bound just used for even
discriminants. By Mertens' theorem the range $p_4>X^{1/L}$
contributes $O(XL^3\log L/\log X)$, since the sum of $1/p_4$
over that range is $O(\log L)$.

For $p_4\le X^{1/L}$ we have $\log(X/m)\sim\log X$ uniformly.
By the prime number theorem in arithmetic progressions the number
of primes up to $X/m$ in either prescribed odd class modulo four
is asymptotic to $X/(2m\log X)$. Imposing $p_5>p_4$ costs at most
$X^{5/L}$ tuples in all. In the first count $m$ determines the class
of $p_5$. In the second count every prime must be $3\bmod4$.
By Mertens' theorem in progressions the two sums of $1/m$ are
asymptotic to $L^4/4!$ and $(L/2)^4/4!$, respectively.
This proves both estimates.

It remains to average products of signs. Choose any nonempty subset
of the ten symbols and multiply its members. We shall show that
the sum of this product over the tuples in the second count is
$o(N(X))$. Expanding the indicator of any prescribed set of signs
then gives equidistribution.

We may suppose that
\[
       p_1>(\log X)^{16},\qquad p_{i+1}>p_i^3\quad(1\le i<5).
\]
Indeed, $\sum_{p\le(\log X)^{16}}1/p=O(\log L)$, and for fixed $p$
we have $\sum_{p<q\le p^3}1/q=O(1)$. Thus the excluded terms in the
sum of $1/m$ contribute $O(L^3\log L)$. For the last pair a violation
would imply $p_4\ge X^{1/30}$, already excluded for large $X$.

Divide the five ranges into dyadic intervals. Pick one of the symbols
in our product, say $\symb q p$ with $P<p\le2P$ and $Q<q\le2Q$.
We have $Q\ge P^3/2$. Fix the other three primes. Every remaining
symbol depends on at most one of $p,q$, and for fixed $p$ the size
conditions on $q$ cut out an interval $I_p$. Thus the sum takes the form
\[
   \sum_{Q<q\le2Q}\beta_q
   \sum_{\substack{P<p\le2P\\p\ {\rm prime}}}
       \alpha_p\,{\bf1}_{I_p}(q)\symb q p ,
   \qquad |\alpha_p|,|\beta_q|\le1 ,
\]
where $\beta_q$ vanishes unless $q$ is a prime of the required class.
By Cauchy--Schwarz in $q$ we can extend the second moment of the
inner sum to all integers in the interval. The square of the displayed
sum is at most
\[
     O\bigl(Q(PQ+P^4)\bigr)=O(PQ^2).
\]
Indeed, the diagonal in the second moment contributes $O(PQ)$.
When $p\ne p'$ the product of the two characters sums to zero
over a full period $pp'$. Its sum over $I_p\cap I_{p'}$ is therefore
$O(P^2)$, and there are $O(P^2)$ pairs.

For a nonempty box the product of its five lower endpoints is at most
$X$. Summing over the three fixed variables thus gives $O(X/\sqrt P)$
per box. Since $2P>(\log X)^{16}$, the $O((\log X)^5)$ boxes together
contribute $o(N(X))$, as claimed.

It remains to count the orders of the five primes that give
\eqref{eq:B}. By quadratic reciprocity $F$ is the adjacency matrix
of a tournament. The translations of $\Z/5\Z$ preserve the displayed
tournament. They are its only automorphisms. Indeed an automorphism
fixing a vertex must fix its two out-neighbors separately, since
it must preserve the edge between them. The same holds for its
two in-neighbors. Thus exactly $5!/5=24$ of the $2^{10}$ labelled
tournaments qualify. The required proportion tends to
\[
        \frac{1/32}{1/2}\,\frac{24}{2^{10}}=\frac{3}{2048}.
        \qedhere
\]
\end{proof}

\section{Three further patterns}\label{sec:other}

What if only three of the five radicals are imaginary? The test
of Lemma~\ref{lem:lift} still works for the following three matrices.
We write a row of $F$ as a string of bits in column order $0,1,2,3,4$.

\begin{theorem}\label{thm:other}
Let $d_0=-4$, $d_1,d_2<0$ and $d_3,d_4>0$. Suppose the five rows
of $F$ occur together in one line of the table
\[
\begin{array}{c@{\quad}ccccc@{\qquad}r}
\toprule
 & F_0&F_1&F_2&F_3&F_4 & \text{Example }D\\
\midrule
\mathrm{I}   &01011&10111&10010&01101&01010&-22260\\
\mathrm{II}  &01010&10111&10001&01001&01110&-31620\\
\mathrm{III} &00011&10010&11011&01101&00110&-41860\\
\bottomrule
\end{array}
\]
Then $\Cl_2(K)\simeq(\Z/2\Z)^4$ and the tower stops in at most
three steps, i.e., $K_4=K_3$. Infinitely many fields occur in each
of the three cases.
\end{theorem}

\begin{proof}
For the last column take respectively the tuples
\[
 (-4,-3,-7,5,53),\quad (-4,-3,-31,5,17),\quad
 (-4,-23,-7,5,13).
\]
Evaluation of the Kronecker symbols gives the indicated entries.
By quadratic reciprocity they do not change if we replace the last
prime by any prime in its class modulo $8p_1p_2p_3$. Dirichlet's
theorem proves the assertion about infinitude.

Take $G$ and $H$ as in Section~\ref{sec:local} and write
$b_{ij}=[x_i,x_j]\in V_2$. Using the five equations
$\sum_j F_{ij}b_{ij}=0$, we can express all ten brackets in terms
of five of them. Call these $b_1,\ldots,b_5$. In each line below,
the first occurrence of the single digit $j$ defines $b_j$.
A string of digits denotes a sum, so $13$ means $b_1+b_3$.
\begin{equation}\label{eq:pairs}
\begin{array}{c|cccccccccc}
 ij&01&02&03&04&12&13&14&23&24&34\\ \hline
 \mathrm{I}   &1&2&3&13&12&4&24&2&5&24\\
 \mathrm{II}  &1&2&1&3&12&4&24&5&2&4\\
 \mathrm{III} &1&2&3&3&12&1&4&5&15&15
\end{array}
\end{equation}
In each line form the five sums $b_{0i}+b_{0j}+b_{ij}$ with
$1\le i<j\le4$ and $(i,j)\ne(1,2)$. They span the five symbols.
Each is $[x_0+x_i,x_0+x_j]$, a bracket of two even vectors.
As in Section~\ref{sec:cycle} this gives $H'=G'$.

Put $s_j=S b_j$ and write $U_i b=[x_i,b]$ for $b\in V_2$.
In cases I and II let $a=U_1 b_3$, and in III let $a=U_1 b_5$.
The entries of row $i$ in the next table are the five $U_i b_j$.
Digits now stand for the $s_j$. Since just the first three radicals
are imaginary, the last row is the sum $U_c=U_0+U_1+U_2$.
\begin{equation}\label{eq:actions}
\setlength{\arraycolsep}{3pt}
\begin{array}{c|ccccc|ccccc|ccccc}
&\multicolumn{5}{c|}{\mathrm{I}}&\multicolumn{5}{c|}{\mathrm{II}}
 &\multicolumn{5}{c}{\mathrm{III}}\\
 i&1&2&3&4&5&1&2&3&4&5&1&2&3&4&5\\ \hline
 0&1&2&3&0&124&1&2&3&0&14&1&2&3&15&1\\
 1&1&2&a&4&124&1&2&a&4&14a&1&2&0&4&a\\
 2&1&2&0&a&5&1&2&0&a&5&1&2&1a&15&5\\
 3&a&2&3&4&4a&1&4&2a&4&5&1&a&3&5a&5\\
 4&12a&24&23a&0&5&2a&2&3&4&4a&15&1a&3&4&0\\ \hline
 c&1&2&3a&4a&5&1&2&3a&4a&5a&1&2&13a&4&15a
\end{array}
\end{equation}

To check the table we use the equations
\begin{equation}\label{eq:thirdrel}
 U_i b_{ij}=S b_{ij},\qquad
 U_i b_{jk}+U_j b_{ki}+U_k b_{ij}=0.
\end{equation}
The first follows from \eqref{eq:twice}, the second from Jacobi's
identity. Substitution from \eqref{eq:pairs} shows that the entries
in \eqref{eq:actions} satisfy both. We must still show that the
equations force these entries.

For the difference of two solutions the first equations leave
two free entries per row. Here are their columns, in row order.
\[
\begin{array}{c|ccccc}
\mathrm{I}&45&35&34&15&12\\
\mathrm{II}&45&35&34&23&15\\
\mathrm{III}&45&35&34&24&12 .
\end{array}
\]
Omit the entry defining $a$, where the difference is zero.
Number the remaining differences $1$ to $9$ in reading order.
For each triple except $012$, Jacobi's identity in \eqref{eq:thirdrel}
sets a sum of differences equal to zero. The indices in each sum are
\[
\begin{array}{c|ccccccccc}
 &013&014&023&024&034&123&124&134&234\\ \hline
\mathrm{I}&16&18&4&249&168&56&3589&9&579\\
\mathrm{II}&1&18&26&4&178&356&58&6&569\\
\mathrm{III}&3&138&246&249&2&6&589&78&8
\end{array}
\]
In I the equations for $013,014,034$ add up to variable $1$ alone.
It vanishes, and substitution gives the other eight zeros. In II
and III successive substitution suffices from the start.
This proves the table even if the six symbols are dependent.

In particular $s_1,\ldots,s_5,a$ span $V_3$. Take $x$ to be any of
$x_1,x_2,x_3,x_4,c$. Somewhere in the row for $x$ there is an entry
$a$ plus a sum of $s_j$. Bracket it once more with $x$.
By \eqref{eq:twice} the result lies in $S V_3$, and by \eqref{eq:S}
so does each $[x,s_j]$. Hence $[x,a]\in S V_3$. These five choices
of $x$ span $V_1$, and we have $V_4=S V_3$.

We need one more observation. Applying \eqref{eq:twice} to $x_0,b_5$
in I and II gives $S s_4=0$. In III the same calculation with
$x_0,b_4$ gives $S(s_1+s_5)=0$. In each case append this vector
in the kernel of $S$ to the five entries in row $c$. The resulting
six vectors span all six symbols. Applying $S$ gives
\[
       V_4=S V_3=S[c,V_2]=[c,S V_2].
\]
In particular $[c,V_3]=V_4$. Lemma~\ref{lem:lift} makes $\gamma_4$
abelian, whence $G'''=1$. Lemma~\ref{lem:derived} now gives both
assertions about $K$.
\end{proof}

\renewcommand{\bibliofont}{\normalsize}

\end{document}